\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1in,headheight=14pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=teal,citecolor=teal,urlcolor=teal]{hyperref}
\hypersetup{pdftitle={Balanced signed sums of primes and Scherk's conjecture},pdfauthor={Remion Bacova and Evan M. Reeves}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\B}{\mathcal B}
\newcommand{\Z}{\mathbb Z}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\newcommand{\code}[1]{\texttt{#1}}
\begin{document}
\renewcommand{\labelitemi}{$\bullet$}
\begin{center}
{\LARGE\bfseries Balanced signed sums of primes\\[3pt] and Scherk's conjecture\par}
\medskip
{\large \href{https://github.com/RemionBacova}{Remion Bacova} {\normalsize (Independent)}
\qquad \href{https://github.com/EMReeves}{Evan M. Reeves}\footnote{Email: \href{mailto:ereeve3@uic.edu}{\nolinkurl{ereeve3@uic.edu}}. Current affiliation: Department of Electrical and Computer Engineering, University of Illinois Chicago, Chicago, IL, USA. This project is independent of Reeves's doctoral research. The University of Illinois Chicago neither sponsored nor endorsed this work.}}\\[4pt]
{\small January 4, 2027}
\end{center}
\begin{abstract}
In 1833 Scherk proposed representing each prime by its predecessors and
$1$, with the largest terms prescribed and equally many plus and minus
signs among the remaining terms. We give an elementary proof and also
show that every prime from $13$ onward is a balanced signed sum of all
smaller primes, using each once and including $1$ precisely at even ranks.
The first author's earlier proof used a computation through ten million odd
primes. We replace it with an interval argument starting from $3,5,7,11$.
For every even $m\ge8$, balanced sums of the first $m$ odd primes cover
every integer of the admissible residue modulo four in $[-m^2/4,m^2/4]$.
The same holds if $13$ is deleted before taking the prefix.
We formalize the interval theorem and both representations in Lean~4.
\end{abstract}

\noindent\textbf{2020 Mathematics Subject Classification.} 11P32 (primary); 11A41, 68V15 (secondary).\\
\textbf{Keywords.} Scherk's conjecture, signed sums of primes, balanced signs, subset sums of fixed
size, Bertrand's postulate, Lean~4.

\section{The two representations}
Write $p_1=2,p_2=3,\ldots$ and let $\B(a_1,\dots,a_{2r})$ denote the set of
$\sum_i\epsilon_i a_i$ with $\epsilon_i\in\{-1,1\}$ and $\sum_i\epsilon_i=0$.
For example, $17=-2-3+5-7+11+13$. Scherk's version instead gives
$17=(1+2-3-5+7-11)+2\cdot13$. Only the parentheses must balance in the
second identity. The distinction matters when comparing the two results.

\begin{theorem}[Bacova {\cite[Theorem 1]{bacova}}]\label{ext}
For every $n\ge6$,
\[
 p_n\in\begin{cases}
 \B(p_1,\ldots,p_{n-1})& n\ \text{odd},\\
 \B(1,p_1,\ldots,p_{n-1})& n\ \text{even}.
 \end{cases}
\]
Neither rule succeeds at the applicable ranks $2\le n\le5$.
\end{theorem}

\begin{theorem}[Scherk's balanced assertion {\cite[p.~204]{scherk}}, Bacova {\cite[Theorem 2]{bacova}}]\label{sch}
For every $n\ge3$,
\[
\begin{aligned}
 p_n-2p_{n-1}&\in\B(1,p_1,\ldots,p_{n-2})&& (n\ \text{odd}),\\
 p_n-p_{n-2}-p_{n-1}&\in\B(1,p_1,\ldots,p_{n-3})&& (n\ \text{even}).
\end{aligned}
\]
\end{theorem}
The first author's computer-assisted proof \cite{bacova} introduced the
sliding argument. We balance two blocks separately, choosing their lengths
so that the first block's interval absorbs every jump in the second.

\paragraph{The sign of 2.}
As observed in \cite{bacova}, every representation in Theorem~\ref{ext}
has the same sign on $2$. Indeed, subtracting $1$ from each entry leaves
the signed sum unchanged by balance. Modulo four, each odd prime congruent
to $3$ now contributes $2$ regardless of sign, and every other odd entry
contributes zero. Hence the sign on $2$ is negative precisely when an odd
number of primes up to and including $p_n$ are $3$ modulo four.

\section{Prior work and the role of balance}
Scherk discussed the number of positive and negative terms explicitly
\cite[p.~204]{scherk}. As Bacova emphasizes \cite{bacova}, Scherk counts
only the signs left after fixing the largest term or terms.
A common formulation of his problem asks for a choice of signs without
specifying their number. This distinction is already visible in the opening
two theorems of Pillai \cite[p.~164]{pillai}. Our check of Pillai's
original text covers pp.~164--168. The classical literature includes
Sierpi\'nski \cite{sier}, Teuffel \cite{teuffel} and Brown \cite{brown}.
Lee \cite{lee} treated representations for increasing sequences, while Shapiro
and Waxman \cite{shapiro} gave a linear-time sign-selection procedure for
the classical problem. Prescribing signs on part of a list, as in the direction
studied by Panaitopol \cite{pan}, leaves a separate question about the total
number of negative signs. Related variants concern prime powers \cite{powers}
and selected subsequences of primes \cite[Theorem~2.1]{kuz}.
Kuzmanis \cite[Theorem~2.7]{kuzinterval} also considers intervals of
signed sums of consecutive odd primes, allowing arbitrary sign counts.

For a list of length $2r$ and total $T$, a balanced representation of $v$
amounts to choosing exactly $r$ positions whose entries sum to $(T-v)/2$.
This reformulation makes clear why a count over all subset sizes can miss
the constraint.

Brown's completeness criterion \cite{complete} treats sums of distinct
terms with no prescribed cardinality. For fixed cardinality,
Szemer\'edi and Vu \cite[Theorem~7.1]{sv} prove a progression theorem.
For example, their case $d=1$ gives an arithmetic progression of length
$\gg m^2$ among sums of $m/2$ distinct elements of an $m$-element set in
$[1,N]$ when $m^2/N$ is sufficiently large. Our application requires
a specified centre and common difference as well as length.

Another approach studies coefficients of
\[
 \prod_{i=1}^{m}(x^{a_i}+x^{-a_i}).
\]
Andrica and Ionascu \cite[Section~2.2]{andrica} relate such counts for primes to
representations of the last prime by its predecessors. Baker and Wagner
\cite[Section~2.2.2]{baker} obtain an asymptotic formula for the prime case.
The balanced count instead extracts $[x^v y^0]$ from
$\prod_i(yx^{a_i}+y^{-1}x^{-a_i})$. Summing over all powers of $y$ can
conceal an empty central coefficient. For example $11=2-3+5+7$, but the
largest balanced value on those four entries is 7.

Bacova \cite[Lemmas~4--6 and Proposition~7]{bacova} uses fixed-cardinality
subset sums and an initial block that fills gaps between successive sums
from the remaining entries. His computer-assisted proof verifies induction
conditions through $10^7$ odd primes. We work directly with signed values,
balance the two blocks separately, and choose the first block close to half
the length. This makes an elementary estimate on the spread of the second
block sufficient. We make no claim to priority for the representation statements.

\newpage
\section{Growing a balanced interval}
For a nonempty even list $A$ of odd integers, every balanced sum has residue
$\rho(A)=\sum_{a\in A}a-|A|\pmod4$, since the $|A|/2$ negated entries are odd.
Call $C\in\Z_{\ge0}$ an \emph{attained radius} if $C\in\B(A)$ and
\[
 [-C,C]\cap(\rho(A)+4\Z)\subseteq\B(A).
\]
The residue is even, so negating all signs preserves it. A radius need not
be maximal. On $(3,5,7,11)$ the negative pairs $(5,7),(3,7),(3,5)$ give
$2,6,10$, respectively. Sign reversal supplies their negatives, giving radius 10.

\begin{lemma}[Concatenation]\label{cat}
Let $A$ have attained radius $C$. Append $2h$ increasing odd primes
$b_1<\dots<b_{2h}$ larger than all entries of $A$, with $h\ge1$ and $b_1>3$.
Suppose $b_{j+1}-b_j\le C+2$ for each $1\le j<2h$. The combined list has
attained radius $C+D$, where
\[
 D=\sum_{i=1}^{h}(b_{h+i}-b_i)\ \ge\ h(3h-\delta_h),
 \qquad \delta_h=h\bmod 2\in\{0,1\}.
\]
\end{lemma}
\begin{proof}
Start with the first $h$ tail positions positive. Move the rightmost positive
position one place at a time to position $2h$, then the next to $2h-1$, and
continue. A swap increases the sum by $2(b_{j+1}-b_j)$, a multiple of four
at most $2C+4$. The sums run from $-D$ to $D$. At a tail sum $t$, the
first block supplies every admissible value from $t-C$ to $t+C$.
For the next sum $t'$, the next interval starts at $t'-C\le t+C+4$.
All these intervals have the same residue, so their union misses no lattice
point. Both endpoints are attained. This is the signed version of the
sliding step in \cite[Lemmas~4--5]{bacova}.

Three distinct odd primes exceeding 3 span at least six units. Otherwise
they would be three consecutive odd integers, one divisible by 3. Pairing the
$h$ index steps from $i$ to $h+i$ gives at least six per pair and at least
two for an unpaired step. Summation gives the claimed bound.
\end{proof}

\section{Prime estimates with integer certificates}
Write $\pi(x)$ for the number of primes at most $x$. We use Bertrand's
postulate in the form $p_{j+1}\le2p_j$ \cite[Theorem~1.1]{galvin}.
For clarity we give the elementary estimates used in the formal proof.

\begin{lemma}\label{primes}
We have $p_{100}\le1120$, and
\[
 p_{m+3}+11\le m^2/4\quad(m\ge40),\qquad
 p_{m+2}\le m^2/9\quad(m\ge100).
\]
\end{lemma}
\begin{proof}
Let $x=2u$ with $u\ge4$. Then
\[
 2^x < u\binom{2u}{u}\le x^{\pi(x)+1}.
\]
For the first inequality start at $u=4$ and observe that the middle expression
grows by a factor $4+2/u$ at the next step. For the second, the contribution
of $p^j$ to the valuation of the binomial coefficient is
$\lfloor 2u/p^j\rfloor-2\lfloor u/p^j\rfloor\in\{0,1\}$.
Hence the entire factor from each prime is at most $x$
\cite[Claim~2.1]{galvin}. Thus $x^k\le2^x$ implies $p_k\le x$.
At $x=1120$, use $1120^{100}<2^{1100}$.

\newpage
For the other estimates use the two rows below. Here $m\ge b$.
\[
\begin{array}{c|ccc|cc}
 b& c & d & r & x & k\\ \hline
40&4&5&4&2(\lfloor m^2/8\rfloor-6)&m+3\\
100&9&10&2&2\lfloor m^2/18\rfloor&m+2
\end{array}
\]
In both rows $(b^2/c)^d\le 2^{b+r}$ and $(1+1/b)^{2d}\le2$ by integer
multiplication. For instance the first row requires $400^5\le2^{44}$
and $41^{10}\le 2\cdot40^{10}$. For the second use
$100^{20}\le9^{10}2^{102}$ and $101^{20}\le2\cdot100^{20}$.
Since $(1+1/m)^{2d}$ decreases, induction gives
$x^d\le(m^2/c)^d\le2^{m+r}$. Also $(m+r)k\le dx$.
Indeed the two lower bounds for $dx-(m+r)k$ obtained by discarding
less than one in each floor are $m^2/4-7m-82$ and $m^2/9-4m-24$.
Each is positive at the indicated threshold and increasing thereafter.
Therefore $x^{dk}\le2^{dx}$, so $p_k\le x$. The chosen $x$ gives both conclusions.
\end{proof}

\section{The two prime lists}
Let $A_m^{(0)}$ be the first $m$ odd primes. For $A_m^{(1)}$ first remove 13
from the odd primes, then take the first $m$ entries. Either list ends at or
before $p_{m+2}$.

\begin{theorem}\label{rad}
For every even $m\ge8$ each list has an attained radius $C_m\ge m^2/4$.
\end{theorem}
\begin{proof}
Both lists start with $(3,5,7,11)$. The small prime data used below can
be checked by sieving through 179 with $2,3,5,7,11,13$.
\[
\begin{array}{rrrrrrrrrrr}
2&3&5&7&11&13&17&19&23&29\\
31&37&41&43&47&53&59&61&67&71\\
73&79&83&89&97&101&103&107&109&113\\
127&131&137&139&149&151&157&163&167&173&179
\end{array}
\]
For $8\le m\le18$, use the first four entries and set $h=(m-4)/2$.
The remaining gaps are at most $12=10+2$. Lemma~\ref{cat} gives radius
at least $10+3h^2-h\ge(h+2)^2$. The actual radii given by $10+D$ for the
two lists are $44,48$ at $m=10$ and $76,74$ at $m=12$.

For even $m\ge20$, suppose the theorem holds at every smaller even
length at least eight. Set
\[
 s=2\lfloor m/4\rfloor-2\,\mathbf{1}_{m\equiv4\pmod8},\qquad h=(m-s)/2 .
\]
Then $s\ge8$, $m/2-2\le s\le m/2$, and $s=m/2$ only if $8\mid m$.
The first $s$ terms have radius $C_s\ge s^2/4$.

\newpage
We check the internal gaps of the remaining $2h$ terms in three ranges.
\begin{itemize}
\item For $20\le m\le38$ the endpoint is at most $p_{40}=173$.
The gaps are at most $14$, whereas $C_s+2\ge18$.
\item For $40\le m\le98$ the endpoint is at most $p_{100}\le1120$ and
$s\ge20$. Continue the prime list with the following selected primes,
whose primality is checked by trial division by primes through 31:
\[
 179,\ 271,\ 367,\ 461,\ 557,\ 653,\ 751,\ 839,\ 937,\ 1031,\ 1123.
\]
Their gaps are at most $98$, so the actual gaps are at most $98<102\le C_s+2$.
\item For $m\ge100$ each gap is at most half its upper endpoint by
Bertrand's postulate. The omitted prime 13 lies below the entire tail.
Lemma~\ref{primes} gives the upper bound
\[
 p_{m+2}/2\le m^2/18\le(m-4)^2/16\le s^2/4,
\]
where $(1-4/m)^2\ge(24/25)^2>8/9$.
\end{itemize}
Lemma~\ref{cat} now gives an attained radius at least $s^2/4+3h^2-h\delta_h$.
Subtracting $m^2/4$ gives $h(2h-s-\delta_h)$. When $2h=s$, the choice of $s$
forces $h$ even. Otherwise $2h-s\ge2$. This proves the induction. The
adjustment of $s$ matters already at $m=20$, where $s=10$ would give only
$95$ from this lower bound, while $s=8$ gives $124$.
\end{proof}

\section{Restoring the reserved terms}
\begin{proof}[Proof of Theorems~\ref{ext} and~\ref{sch}]
Use the following construction for $m\ge12$ and for the three ordinary
rows at $m=10$. In each row $v$ denotes the required value of the free terms.
\begin{center}
\begin{tabular}{@{}llll@{}}
\toprule
Case & Pair & Remaining terms & $v$\\
\midrule
Theorem~\ref{ext}, even $n$ & $1,2$ & $A_{n-2}^{(0)}$ & $p_n$\\
Theorem~\ref{ext}, odd $n$ & $2,13$ & $A_{n-3}^{(1)}$ & $p_n$\\
Theorem~\ref{sch}, odd $n$ & $1,2$ & $A_{n-3}^{(0)}$ & $p_n-2p_{n-1}$\\
Theorem~\ref{sch}, even $n$ & $1,2$ & $A_{n-4}^{(0)}$ & $p_n-p_{n-2}-p_{n-1}$\\
\bottomrule
\end{tabular}
\end{center}
Give the reserved terms opposite signs. Their difference $d$ in absolute
value is 1 or 11. Since $v$ and $d$ are odd, $v-d$ and $v+d$ have different
even residues modulo four. Exactly one matches the remaining list. Thus
$C_m\ge |v|+d$ suffices. The prime 13 is the first odd prime outside the four
used to start the induction.

\newpage
In the last two rows, strict increase and $p_n\le2p_{n-1}$ give
$-p_{n-1}<v<p_{n-1}$. Hence $|v|+d\le p_{m+3}+11$ in all four rows.
Lemma~\ref{primes} and Theorem~\ref{rad} settle $m\ge40$.
The following comparisons use $10+D$ or the spread bound through 18,
the calculation at 20, and $m^2/4$ thereafter.
\begin{center}
\begin{tabular}{@{}lrr@{}}
\toprule
Even $m$ & Lower bound for $C_m$ & Upper bound for $p_{m+3}+11$\\
\midrule
12&74&58\\14&80&70\\16&112&78\\18&150&84\\20&124&94\\22&121&108\\
24, 26&144&120\\28 through 38&196&190\\
\bottomrule
\end{tabular}
\end{center}
At $m=10$ the three ordinary rows need only $p_{13}+1=42\le44$.
In the omitted-prime row $n=13$ and the list sums to 182. Of $41\pm11$,
only 52 has residue $182-10\pmod4$, beyond the guaranteed 48.
Here the following direct witness gives both 2 and 13 positive signs.

For each remaining case the table lists the negative terms. All other free
terms are positive. A dash marks a case outside the claim or already covered.
\begin{center}
\begin{tabular}{@{}rrll@{}}
\toprule
$n$ & $p_n$ & Theorem~\ref{ext} & Theorem~\ref{sch}\\
\midrule
3&5&---&2\\
4&7&---&2\\
5&11&---&2, 5\\
6&13&1, 2, 5&3, 5\\
7&17&2, 3, 7&1, 7, 11\\
8&19&1, 3, 5, 11&2, 7, 11\\
9&23&2, 3, 5, 17&2, 5, 13, 17\\
10&29&1, 2, 3, 7, 23&1, 5, 13, 17\\
11&31&3, 5, 7, 11, 23&2, 3, 17, 19, 23\\
12&37&---&1, 2, 17, 19, 23\\
13&41&3, 5, 7, 11, 23, 29&---\\
\bottomrule
\end{tabular}
\end{center}
Finally, for $n=2,3,4,5$ in Theorem~\ref{ext} the largest balanced values
are $1,1,5,7$, respectively. Each is smaller than $p_n$.
\end{proof}

\newpage
\section{Formal verification and methodology}
The ancillary file \code{BalancedScherk.lean} uses Lean~4.19.0 and Mathlib
v4.19.0. In namespace \code{Scherk}, the inductive predicate
\code{Signs l b z} assigns every entry of the list once, with sign excess
$b$ (positive count minus negative count) and signed value $z$. Its empty
case has sign excess and value zero. The two recursive cases prepend
one term with either sign. The function \code{P} indexes primes from zero,
so \code{ZP (n-1)} represents $p_n$ at the ranks used here.

The declarations \code{extension} and \code{exceptions} prove Theorem~\ref{ext},
\code{balancedScherk} proves Theorem~\ref{sch}, and \code{radius} proves
Theorem~\ref{rad} for both lists. In \code{Radius}, the endpoint itself
specifies the residue class. The formal walk moves negative entries through
positive ones, giving the same interval argument. Numerical certificates are
checked by kernel reduction. The axiom reports for all four declarations
list only \code{propext}, \code{Classical.choice} and \code{Quot.sound}.
The elementary argument above can be checked independently of the software.

\begin{center}
\begin{tabular}{@{}ll@{}}
\toprule
Argument & Lean declarations in \code{Scherk}\\
\midrule
Sliding and coverage & \code{bubble}, \code{sweep}, \code{Walk.cover}, \code{extend}\\
Spread of a prime block & \code{Astep}, \code{Atwo}, \code{spread}\\
Prime bounds & \code{Pupper}, \code{targetPrime}, \code{gapPrime}, \code{p100}\\
Base and induction & \code{seed}, \code{smallGood}, \code{certGap}, \code{radius}\\
Reserved pairs & \code{ordinary}, \code{skipped}\\
\bottomrule
\end{tabular}
\end{center}

For example, \code{Good e m} asserts the existence of a radius $C$
with $4C\ge m^2$. It also retains $C\ge44$ when $m=10$ and
$C\ge p_{m+3}+11$ when $m\ge12$. The switch $e=1$ skips $13$ at
zero-based index four, leaving the first four terms unchanged.
The proof of \code{skipped} requires $m\ge12$, so the direct witness
\code{Extension13} is essential to the formal argument as well.
The separate observation about the sign of $2$ in Section~1 is a
consequence of the elementary congruence there and is outside the
four formal statements.

\paragraph{Author contributions.}
Bacova obtained the two representation theorems and developed the
computer-assisted proof and sliding argument in \cite{bacova}. Reeves
directed the computational replication \cite{replication} and proposed
replacing the large finite verification with an elementary argument.
He directed the development and adversarial review of that argument
and its formalization in Lean~4. The disclosure below details the role
of AI in this work.

\section*{AI Disclosure}
Bacova used Anthropic's Claude extensively in the earlier work
\cite{bacova}. Under Reeves's direction, \mbox{OpenAI} ChatGPT (Codex, GPT-6)
contributed to mathematical discovery by proposing and developing the
elementary interval argument that replaces the large finite verification.
It also reproduced the computations, searched the literature, drafted
the manuscript, and wrote and tested the Lean formalization. Separate
sessions of the same model checked the proof for errors. These checks
do not constitute external peer review. \textbf{The authors are still
verifying this work manually.}
\end{document}